\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,geometry,graphicx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{hyperref}
\definecolor{navy}{HTML}{193957}
\definecolor{teal}{HTML}{00665F}
\definecolor{rust}{HTML}{A33D19}
\definecolor{muted}{HTML}{485B69}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal,
 pdftitle={Linear-size weak epsilon-nets for planar point sets in convex position},
 pdfauthor={Gabriel Nivasch},bookmarksnumbered=true,
 pdfsubject={MSC2020 Primary 52A35. Secondary 52A37, 68U05, 52A10.},
 pdfkeywords={Weak epsilon-net, convex position, geometric transversal, combinatorial convexity, convex chain}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathcal N}

\newcommand{\PP}{\widehat P}
\newcommand{\QQ}{\widehat Q}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\tikzset{graph/.style={navy,line width=1.05pt,line join=round},
    guide/.style={muted,densely dashed,line width=.55pt},
    chord/.style={teal,line width=1pt},highlight/.style={rust,line width=1.2pt}}
\title{\vspace{-1.8em}\bfseries Linear-size weak $\varepsilon$-nets for planar point sets\\ in convex position}
\author{Gabriel Nivasch\\[2pt]\small Ariel University}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
Every finite planar point set in convex position admits a weak $\eps$-net of size
$O(1/\eps)$ with respect to convex sets. This is optimal and removes the inverse
Ackermann factor in the bound of Alon, Kaplan, Nivasch, Sharir, and Smorodinsky.
We prove a geometric statement for a convex polygonal chain with $n$ edges.
There is a set of $O(n)$ points meeting every convex set that intersects the
relative interiors of at least a fixed number of distinct edges. The main
difficulty is to choose the locations of the net points when the slope
changes of the chain and their horizontal first moments vary in opposite
directions. We encode the moments by dyadic intervals in cumulative slope
coordinates and use a lemma on covers of a partially ordered set to keep
only linearly many pairs of scales.
\par\medskip\noindent
\textit{MSC2020.} Primary 52A35. Secondary 52A37, 68U05, 52A10.
\par\smallskip\noindent
\textit{Keywords.} Weak $\eps$-net, convex position, geometric transversal,
combinatorial convexity, convex chain.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $S$ be a nonempty finite set in $\R^d$ and let $0<\eps\le1$.
A \emph{weak $\eps$-net} for $S$ with respect to convex sets is a finite
set $\NN\subset\R^d$ such that
\[
 |C\cap S|\ge \eps |S|\quad\Longrightarrow\quad C\cap\NN\ne\varnothing
 \qquad\text{for every convex set }C\subseteq\R^d.
\]
Equivalently, $\NN$ must meet $\conv T$ for each $T\subseteq S$ of size
$\lceil\eps |S|\rceil$. We write $r=1/\eps$.

Allowing points of $\NN$ outside $S$ is essential even for the vertices of
a convex polygon. For such a set $S$, every subset $T$ satisfies
$S\cap\conv T=T$. Hence the minimum size of a net constrained to lie in $S$
is exactly $|S|-\lceil\eps|S|\rceil+1$. We show that without this constraint
the worst-case answer is linear in $r$.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that every finite nonempty set $S$
in convex position in $\R^2$ has a weak $\eps$-net of size at most $C/\eps$
with respect to convex sets.
\end{theorem}

The order of growth is best possible. For $r\ge1$, take $\lfloor r\rfloor$
points in convex position. Each singleton has relative size at least $1/r$.
For integral $r$ the same lower bound holds for arbitrarily large multiples
of $r$ by taking $r$ disjoint consecutive blocks of equal size around a convex
polygon. Their hulls are pairwise disjoint.

\subsection{Previous work}

Haussler and Welzl~\cite{HW} introduced the theory of $\eps$-nets in geometric
range spaces. For the family of all convex sets, Alon, B\'ar\'any, F\"uredi,
and Kleitman~\cite{ABFK} proved the existence of weak $1/r$-nets whose size
depends only on $r$ and the dimension. In the plane their bound was $7r^2$.
Weak nets also play a role in the proof by Alon and Kleitman~\cite{AK}
of the Hadwiger--Debrunner $(p,q)$-theorem.

For unrestricted planar point sets, Rubin~\cite{Rubin} proved an upper bound
of $O_\eta(r^{3/2+\eta})$ for every $\eta>0$. The stretched grid of
Bukh, Matou\v sek, and Nivasch~\cite{BMN} gives a lower bound of
$\Omega(r\log r)$ in the plane and $\Omega_d(r\log^{d-1}r)$ in each fixed
dimension $d\ge2$. Thus the restriction to convex position in
\thmref{thm:main} is necessary.

Chazelle, Edelsbrunner, Grigni, Guibas, Sharir, and Welzl~\cite{CEGGSW}
obtained a bound of $O(r(\log r)^{\log_2 3})$ for planar point sets in
convex position. They also gave an optimal $O(r)$ construction for the
vertices of a regular polygon using a tessellation of the hyperbolic plane.
Alon, Kaplan, Nivasch, Sharir, and Smorodinsky~\cite{AKNSS} improved the
general convex-position bound to $O(r\alpha(r))$, where $\alpha$ is the
inverse Ackermann function. The gap between this bound and $\Omega(r)$ was
posed explicitly in the discussion of~\cite{AKNSS} and again in the concluding
remarks of~\cite{BMN}. \thmref{thm:main} closes this gap.

The argument in~\cite{AKNSS} partitions the input in cyclic order and places
a separator between consecutive blocks. A choice of points from distinct
blocks partitions the separators into intervals. Two crossing chords with
endpoints in four different intervals intersect inside the hull of the chosen
points. Fixing one endpoint reduces the construction to stabbing chains of
consecutive intervals with triples of indices. A triple stabs a chain
if its entries lie in three distinct intervals. For every fixed chain length
$k\ge6$, the minimum number of triples needed to stab all such chains in
$\{1,\ldots,n\}$ is superlinear in $n$~\cite{AKNSS}. This lower bound
concerns a sufficient combinatorial condition for piercing the hulls. In our
construction the locations of the piercing points depend on the abscissae
of the separators and the changes of slope between them.

There is a related distinction in higher dimensions. Matou\v sek and
Wagner~\cite{MW} and subsequently Alon et al.~\cite{AKNSS} studied weak nets
for points on the moment curve. For the diagonal of a stretched grid,
Bukh et al.~\cite{BMN} proved superlinear lower bounds already in dimension
three, where the bound is $\Omega(r\alpha(r))$. A more recent quadratic
lifting construction of Bhore, Browne, and Zheng~\cite{BBZ} gives an
$\Omega(r^{3/2})$ lower bound in $\R^3$. We return to the convex position
of their lifted points in \secref{sec:remarks}.

\subsection{The geometric statement and the proof idea}

A \emph{convex chain} will mean the graph of a continuous convex piecewise
linear function on a compact interval, with the maximal linear pieces as
edges. An open edge is its relative interior. The following is the main
geometric result.

\begin{theorem}[Piercing a convex chain]\label{thm:chain}
There are absolute constants $M$ and $C_0$ with the following property.
For every convex chain with $n$ edges there is a set of at most $C_0n$
points meeting every convex set that intersects at least $M$ distinct open
edges of the chain.
\end{theorem}

In particular, the same set works for all choices of one point on each of
any $M$ open edges. We call such a choice a \emph{query}. For the proof it
suffices to find a point of the constructed set inside the hull of the query.

Our construction compares the vertical distances of two chords from the
chain. Each such distance is a nonnegative linear combination of the jumps
of slope. By looking at pairs of intervals on the horizontal axis, we handle
queries in which either the slope change grows substantially to the right
or its first moment is concentrated on the left. An unpierced query then
contains a sequence on which slope changes decrease rapidly while their
first moments increase rapidly.

In this last case two problems arise. The origin for the first moments
depends on the query, and even a linear list of possible values for each
of two quantities could lead to quadratically many pairs. We address the
first problem by reversing the order of summation in the formula for a
first moment and discretizing the resulting sum in the slope coordinate.
For the second problem we define a partial order on the vertices of the
chain. Two consecutive maximal elements in a query interval determine a
pair of scales. We show that a linear number of covers in the full order
suffice whenever two such pairs are available. A final argument recovers a
suitable horizontal coordinate from the selected cover alone.

\section{From discrete points to open edges}\label{sec:reduction}

\begin{proof}[Proof of \thmref{thm:main} assuming \thmref{thm:chain}]
First assume every point of $S$ is a vertex of its convex hull. After a
rotation, all abscissae are distinct. Partition $S$ into the lower and upper
chains, assigning each common endpoint to just one chain. Any subset of
relative size at least $\eps$ has relative size at least $\eps$ on some
nonempty chain. We may therefore take the union of two nets. Reflecting
the upper chain in the horizontal axis reduces both cases to a lower chain.

Let $n$ be the number of input points on this chain and put
$k=\lceil\eps n\rceil$, $B=M+2$. If $k<2B$, use the whole chain, since
$n<2B/\eps$. Otherwise let $h=\lfloor k/B\rfloor$ and mark every $h$th
point in increasing order of abscissa, as well as the two endpoints.
Include all the marks in the net. Their number is at most
$2+n/h\le2+2B/\eps$.

Let $g$ linearly interpolate the marked points. Apply \thmref{thm:chain}
to the graph of $g$ and include its piercing set in the net.
A $k$-element subset avoiding all marks occupies at least $k/(h-1)>B$
open gaps. Choose one representative per occupied gap. Discard the two
extreme representatives and lift each remaining representative vertically
to the graph of $g$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=1.05cm,font=\small]
\fill[teal!7] (0.6,2.42) -- (2.9,.55125) -- (5.3,.01125)
 -- (7.7,.91125) -- (9.4,2.42) -- cycle;
\draw[muted,thin,domain=0:10,samples=61] plot (\x,{.125*(\x-5)^2});
\draw[chord] (.6,2.42) -- (9.4,2.42);
\draw[graph] (0,3.125) -- (1.8,1.28) -- (4,.125) -- (6.5,.28125)
 -- (8.9,1.90125) -- (10,3.125);
\foreach \x in {0,1.8,4,6.5,8.9,10}
 \fill[navy] (\x,{.125*(\x-5)^2}) ++(-.048,-.048) rectangle ++(.096,.096);
\foreach \x in {.6,2.9,5.3,7.7,9.4}
 \fill[teal] (\x,{.125*(\x-5)^2}) circle (1.65pt);
\foreach \x/\y in {2.9/.7025,5.3/.20625,7.7/1.09125}{
 \draw[highlight,-{Stealth[length=2.7pt,width=3.3pt]}] (\x,{.125*(\x-5)^2}) -- (\x,\y);
 \draw[fill=white,rust,thick] (\x,\y) circle (1.55pt);}
\node[above,teal] at (5,2.42) {chord of the two extreme representatives};
\draw[thin,navy] (3.5,1.58) -- (3.16,.566);
\node[above,navy] at (3.5,1.58) {graph of $g$};
\draw[thin,rust] (6.14,1.38) -- (5.32,.28);
\node[above,rust] at (6.14,1.38) {lifted point};
\end{tikzpicture}
\caption{The squares are marks and the solid disks are representatives.
The interior representatives lift to distinct open edges. The shaded polygon
is the hull of the representatives before lifting.}
\label{fig:lift}
\end{figure}

Each lifted point belongs to the hull of the original representatives
(Figure~\ref{fig:lift}). Indeed, it lies above its original point by
convexity. Both marks bounding its gap lie between the extreme representatives
and below their chord, so the lifted point lies below that chord as well.
The hull thus contains points on at least $M$ distinct open edges of the
graph of $g$. This proves the claim.

If points in the relative interiors of boundary edges are allowed, add
$\delta x^2$ to the ordinates on each lower chain, after reflection where
needed. This gives strictly convex chains for $\delta>0$. The cardinality
bound is uniform in $\delta$. Restrict the nets to the perturbed hulls and
pad them to a fixed size by repetitions. As $\delta\downarrow0$, take a
convergent subsequence of these bounded tuples. For each fixed subset,
its perturbed hulls converge to its original hull, so the limiting tuple
meets every required hull. A collinear input can be handled as one chain.
\end{proof}

\section{Chord heights and separated abscissae}\label{sec:easy}

We now prove \thmref{thm:chain}. Let $g$ be the function defining the
chain. Denote the abscissae of its internal vertices, or \emph{knots}, by
$X_1<\cdots<X_N$ and the positive slope changes there by
$\mu_1,\ldots,\mu_N$. Identify each point of the graph with its abscissa.
We can assume the chain has at least $M$ edges. By a vertical rescaling
we may also assume $\sum_i\mu_i=1$. We carry out all constructions for
both $g(x)$ and $g(-x)$ and transform the resulting sets back to the
original coordinates. Thus we may choose the horizontal orientation
separately in the analysis of each query.

For $s\le t$ and a real number $o$, write
\[
 V(s,t)=\sum_{s<X_i<t}\mu_i,\qquad
 U_o(s,t)=\sum_{s<X_i<t}(X_i-o)\mu_i.
\]
Both sums are zero when $s=t$.
We call $V$ the mass and $U_o$ the first moment about $o$. They have a
simple geometric interpretation. If the line supporting an edge is written
as $y=\sigma(x-o)-\beta$, then crossing the knot $X_i$ from left to right
increases $\sigma$ by $\mu_i$ and $\beta$ by $(X_i-o)\mu_i$.

For $s<t$ and $x\in[s,t]$ let $H_{st}(x)$ be the vertical distance from $(x,g(x))$
up to the chord $st$. Writing $g$ as the sum of an affine function and
$\sum_i\mu_i(x-X_i)_+$ gives
\begin{equation}\label{eq:height}
 H_{st}(x)=\sum_{s<X_i<t}
 \frac{(\min(x,X_i)-s)(t-\max(x,X_i))}{t-s}\,\mu_i .
\end{equation}
If $a<b<x<c<e$ and $a,b,c,e$ are query points, then all heights
between $H_{bc}(x)$ and $H_{ae}(x)$ above $g(x)$ give points of the
query hull. We will exploit this observation at several horizontal scales.

\subsection{Two cases on the horizontal axis}

\begin{lemma}\label{lem:easy}
There is a set of $O(N)$ points meeting the hull of every five points
$a<b<c<d<e$ on distinct open edges for which
\[
 d-a\ge4(c-a),\qquad e-a\ge2(d-a)
\]
and which satisfy at least one of the inequalities
\begin{equation}\label{eq:easy}
 V(c,d)\ge16 V(b,c)
 \qquad\text{or}\qquad
 U_a(a,b)\ge100 U_a(b,d).
\end{equation}
\end{lemma}

\begin{proof}
For each dyadic $D=2^k$, $k\in\Z$, partition the horizontal axis into
cells $[iD/8,(i+1)D/8)$, $i\in\Z$. Use every pair of occupied cells whose
indices differ by at least 8 and at most 16, calling a cell occupied if it
contains a knot. Let $l$ be the left endpoint of the left cell and $m$ the
leftmost knot in the right cell. Set
\[
 W=\sum_{l+D\le X_i\le l+17D/8}\mu_i.
\]
Include the seven points
\begin{equation}\label{eq:seven}
 \bigl(m,g(m)+2^jDW\bigr),\qquad j=-2,-1,\ldots,4 .
\end{equation}

\step{Counting pairs}
Choose one representative knot per occupied cell at each scale.
The distance between the two representatives of a pair is between
$7D/8$ and $17D/8$. Charge $\delta/D$ to each gap of length $\delta$
between consecutive knots along the interval joining these representatives.
The total charge per pair is at least $7/8$. A fixed gap is charged by
only a bounded number of pairs at a given scale, since both cells must
be within 17 cell widths of the gap. Over all scales its charge is
at most a constant times
$\sum_{D\ge8\delta/17}\delta/D=O(1)$, where the sum is dyadic.
There are $N-1$ gaps, proving the size bound.

\step{Choosing a pair for a query}
Let $A$ be the last knot before $b$. Since $a,b$ lie on distinct open
edges, $a<A<b$. For each dyadic $D$, let $W_D$ be the mass of the knots
in $(A,c)\cap[A+D,A+2D)$. Choose $D$ maximizing $\sqrt D\,W_D$ and a
knot $q$ counted by $W_D$. The maximum is positive because there is a
knot between $b$ and $c$. The cells containing $A$ and $q$ form a pair
of the prescribed kind. For its parameters $m$ and $W$ we have
\begin{equation}\label{eq:winning}
 b<m\le q<c,\qquad 7D/8<m-A<2D,\qquad W_D\le W\le V(b,d).
\end{equation}
Indeed, $l\le A<l+D/8$ and $A+D\le q<A+2D$. The cell containing $q$
starts at or to the right of $l+D$. Moreover $[l+D,l+17D/8]$ contains
$[A+D,A+2D)$ and lies in $(A,d)$, since $d-A\ge4(c-A)>4D$. There is no
knot in $(A,b]$.

\step{Comparing chords}
By \eqref{eq:height}, $H_{bc}(m)\le2D V(b,c)$. Summing over the dyadic
scales about $A$ gives a second estimate
\begin{align*}
 H_{bc}(m)
 &\le \sum_{A<X_i<c}\min(X_i-A,m-A)\mu_i\\
 &\le 2D\sum_{j\in\Z}\min(2^j,1)\,W_{2^jD}\\
 &\le 2DW_D\sum_{j\in\Z}2^{-|j|/2}<12DW.
\end{align*}
The third inequality uses the maximizing property of $D$.

In the first case of \eqref{eq:easy}, the terms of \eqref{eq:height}
with $c<X_i<d$ give
\[
 H_{ae}(m)\ge \frac{m-a}{2}V(c,d)\ge\frac{7D}{16} V(c,d),
\]
since $e-d\ge(e-a)/2$. This is at least $7DW/17$ and at least
$3.5H_{bc}(m)$. In the second case the terms with $a<X_i<b$ give
\[
 H_{ae}(m)\ge U_a(a,b)/2\ge50 U_a(b,d)\ge50(7D/8)W,
\]
since every knot counted by $W$ has $X_i-a>7D/8$.
Thus in both cases $H_{ae}(m)\ge\max(DW/4,2H_{bc}(m))$.
The least of the heights in \eqref{eq:seven} that is at least $H_{bc}(m)$
exists, since the largest height is $16DW$. It is at most $H_{ae}(m)$.
\end{proof}

\subsection{Reduction to the mixed case}

Set
\[
 K=10^6,\qquad L=4000\cdot502+1,\qquad M=2^{4L}.
\]
These constants are chosen for convenience. We call a sequence
$t_0<t_1<\cdots<t_{502}$ on distinct open edges \emph{mixed} if, with
$o=t_0$, every triple $i<j<k$ satisfies
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 t_k-o &\ge K(t_j-o),\\
 U_o(t_j,t_k)&\ge K U_o(t_i,t_j),\\
 V(t_i,t_j)&\ge K V(t_j,t_k).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:thin}
If the query hull misses both sets from \lemref{lem:easy}, one in
each orientation, then the query contains a mixed sequence in one of
the two orientations.
\end{lemma}

\begin{proof}
Bisect the interval between the two extreme query abscissae. Retain the
half containing more points, assigning a midpoint to just one half and
breaking ties arbitrarily. If we retain the left half, record the current
rightmost point, and vice versa. Repeat $4L$ times on the retained points.
At each step there are at least two points before the bisection. Let $y_0$
be a final survivor.

After reflection if necessary, at least $2L$ recorded points are right
endpoints. Whenever we record the right endpoint $x$ of $[u,x]$, each
retained point $v$ satisfies $v-y_0\le (u+x)/2-y_0\le (x-y_0)/2$ since
$u\le y_0$. Read these right endpoints in reverse order and take every
second one until we have $L$. We obtain
\[
 y_0<y_1<\cdots<y_L,\qquad
 y_{j+1}-y_0\ge4(y_j-y_0)\quad(1\le j<L).
\]

Put $G_i=U_{y_0}(y_0,y_i)$. For $1\le i<j<k<L$, apply
\lemref{lem:easy} to $(y_0,y_i,y_j,y_k,y_{k+1})$. Both alternatives in
\eqref{eq:easy} must fail. Since the sums split exactly at points
in open edges, this gives
\[
 V(y_i,y_k)>\frac{17}{16}V(y_j,y_k),\qquad G_k>1.01G_i.
\]
Keep $t_j=y_{4000j}$ for $0\le j\le502$. The extra point $y_L$ ensures
that the preceding argument applies even at the last retained index.
Iterating the first inequality one step at a time with the right endpoint
fixed gives $V(t_i,t_k)\ge(17/16)^{3999}V(t_j,t_k)$ for $i<j<k$,
starting at $y_1$ if $i=0$. Iterating the second inequality two steps
at a time gives $G_{4000k}\ge(1.01)^{2000}G_{4000j}$. Both factors
exceed $K+1$. Subtracting the common term in each estimate proves the
two mass and moment inequalities of \eqref{eq:mixed}. The horizontal
inequality follows from $4^{4000}>K$.
\end{proof}

The problem that remains is to pierce all mixed sequences in a fixed
orientation with a single set of $O(N)$ points.

\section{What a pair of scales must accomplish}\label{sec:geometry}

For the rest of the proof suppose that a mixed sequence has been chosen.
We use the notation
\[
 a'=t_1,\qquad a=t_2,\qquad b=t_{500},\qquad c=t_{501},\qquad f=t_{502}.
\]
The point $o=t_0$ is the origin of the moments in \eqref{eq:mixed}.
For $o<T\le b$ put
\[
 A_T=U_o(o,T),\qquad B_T=V(T,b).
\]
Write $I=\{i:a<X_i<b\}$. For any $T\in\{t_5,\ldots,t_{497}\}$,
$A_T$ has units of height and $B_T$ has units of slope. Their quotient
is a horizontal distance. The following lemma gives the precision needed
when we replace these quantities by two scales $d,e$.

\begin{lemma}\label{lem:certificate}
Suppose $d,e>0$ and $a<m<b$ satisfy, for some $T\in\{t_5,\ldots,t_{497}\}$,
\begin{equation}\label{eq:scales}
 d\le24A_T,\qquad e\le3B_T,\qquad d/e\le m-a\le9d/e.
\end{equation}
Suppose also that for some $z\in I$ we have
\begin{equation}\label{eq:split}
 \sum_{\substack{i\in I\\i\le z}}(X_i-a)\mu_i\le8d,
 \qquad
 \sum_{\substack{i\in I\\i>z}}\mu_i\le2e.
\end{equation}
Then the hull of the mixed sequence contains at least one of the points
\begin{equation}\label{eq:mesh}
 \left(m,g(m)+j\,d/48\right),\qquad j=0,1,\ldots,1248.
\end{equation}
\end{lemma}

The cut $z$ in \eqref{eq:split} need not correspond to $T$. This freedom is
important. The point $T$ gives a lower bound on the length of a vertical
interval inside the hull, whereas $z$ gives an upper bound on its distance
above the graph.

\begin{proof}
Let $\ell$ be the line through $(a,g(a))$ of slope $g'(b)$, which is
defined since $b$ is in an open edge. By \eqref{eq:mixed},
$f-X_i\ge X_i-o$ for $b<X_i<c$. Hence
\begin{align*}
 \ell(f)-g(f)
 &=\sum_{a<X_i<b}(X_i-a)\mu_i
   -\sum_{b<X_i<f}(f-X_i)\mu_i\\
 &\le A_b-U_o(b,c)<0 .
\end{align*}
Thus on $[a,f]$ the line $\ell$ lies below or on the chord $af$.
The function $F=\ell-g$ is nondecreasing on $[a,b]$, where
\begin{equation}\label{eq:deficit}
 F(x)=\sum_{i\in I}\min\{X_i-a,x-a\}\mu_i .
\end{equation}
In particular, splitting this sum at $z$ and using \eqref{eq:split} gives
\[
 F(m)\le8d+2e(m-a)\le26d.
\]

At $T$ the same identity gives $F(T)=U_a(a,T)+(T-a)B_T$.
Moving the origin from $o$ to $a$ leaves a substantial fraction of the
moment. For $X_i>t_3$ we have $X_i-a\ge(1-1/K)(X_i-o)$, and
$U_o(t_3,T)\ge K U_o(o,t_3)$. Consequently,
\[
 U_a(a,T)\ge(1-1/K)U_o(t_3,T)\ge\frac{K-1}{K+1}A_T\ge A_T/2.
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.97cm,y=.93cm,font=\small]
\coordinate (A) at (0,3);
\coordinate (T) at (3,.7);
\coordinate (B) at (8,-.25);
\coordinate (F) at (12,3.8);
\fill[teal!8] (A)--(8,3)--(B)--(T)--cycle;
\draw[graph] (-.3,3.33)--(1.5,1.35)--(4.5,.05)--(6.5,-.25)
 --(9,-.25)--(10.5,.8)--(12.15,4.1);
\draw[chord] (A)--(F);
\draw[teal,dashed,thick] (A)--(11.92,3) node[below left] {$\ell$};
\draw[muted,line width=.8pt] (A)--(T)--(B);
\draw[guide] (8,-.25)--(8,3);
\draw[highlight] (5.7,.187)--(5.7,3);
\draw[guide] (5.7,.187)--(5.7,-.13);
\foreach \y in {.187,3} \fill[rust] (5.7,\y) circle (1.8pt);
\foreach \p in {A,T,B,F} \fill[navy] (\p) circle (1.8pt);
\node[above left] at (A) {$a$};
\node[below=2pt] at (T) {$T$};
\node[below=2pt] at (B) {$b$};
\node[above left] at (F) {$f$};
\node[below=4pt,rust] at (5.7,-.13) {$m$};
\node[above,teal,rotate=3.8] at (6,3.4) {chord $af$};
\node[navy,right] at (10.65,1.12) {$g$};
\draw[muted,thin,{Stealth[length=1.4mm]}-{Stealth[length=1.4mm]}] (3,.78)--(3,2.95);
\node[right] at (3,1.88) {$F(T)$};
\end{tikzpicture}
\caption{The chord comparison, shown after subtracting a linear function
so that $\ell$ is horizontal. The highlighted segment at $m$ lies inside
the hull. The drawing illustrates the comparison for $m>T$ and is not
to scale with respect to the separation conditions.}
\label{fig:chords}
\end{figure}

At abscissa $m$ consider the vertical segment between $\ell$ and the
polygonal path $aTb$ (Figure~\ref{fig:chords}). It is contained in the
hull, since its lower endpoint belongs to that path and its upper endpoint
lies no higher than chord $af$. For $m\le T$, its length is
\[
 \frac{m-a}{T-a}F(T)\ge(m-a)B_T\ge d/3.
\]
For $m\ge T$, its length is a convex combination of $F(T)$ and $F(b)$,
and hence is at least $F(T)\ge A_T/2\ge d/48$. All its heights above
$g(m)$ belong to $[0,26d]$. Since $26\cdot48=1248$, the list
\eqref{eq:mesh} hits the segment.
\end{proof}

\section{Encoding moments without knowing the origin}\label{sec:weights}

The point $o$ in $A_T$ depends on the query. We will construct five
sequences of nonnegative weights on the knots of $g$, using the chain
alone. In each sequence, the sum of the weights on an interval is at
least a fixed fraction of the first moment about its left endpoint,
provided a knot precedes the interval. For each mixed query, one of the
five sequences also gives upper bounds at all its relevant cuts.

\subsection{Translated grids}

For $p\in\{3,5\}$ and $j=0,\ldots,p-1$ use the nested grids
\[
 \frac jp+h\Z,\qquad h=2^{-k},\quad k=0,1,2,\ldots.
\]
A translation refers to one fixed $j$ at all spacings. Modulo $h$ the $p$
translations are equally spaced, since $p$ is odd. Consequently, for an
interval of length $D>0$ there is at most one translation having a grid
point in the interval at any spacing greater than $pD$. Indeed, take the
smallest such dyadic spacing, if it exists. The union of the $p$ grids at
that spacing has consecutive points more than $D$ apart, and it contains
all coarser grid points.

\subsection{A weight for each knot}

Put $s_0=0$ and $s_i=\sum_{j=1}^i\mu_j$, so $s_N=1$. For a nonknot $x$
write $s(x)=\sum_{X_i<x}\mu_i$. The following identity explains the use
of cumulative slopes. For $1\le u\le v\le N$,
\begin{equation}\label{eq:parts}
 \sum_{i=u+1}^{v}(X_i-X_u)\mu_i
 =\sum_{j=u}^{v-1}(X_{j+1}-X_j)(s_v-s_j).
\end{equation}
Each horizontal gap on the right is multiplied by the slope mass still
to come, up to the unknown endpoint $v$. We represent this multiplier
by dyadic lengths and assign the resulting contributions at right endpoints.

Use $p=5$. For each choice of one translation to omit, initialize all
weights $w_i$ to zero. In each of the other four translations consider
all grid intervals $[l,l+h)$ with $0<l+h\le1$. For every $1\le j<N$
such that $s_j\in[l,l+h/2)$, add
\begin{equation}\label{eq:assign}
 \frac h2(X_{j+1}-X_j)
 \quad\text{to } w_i,\qquad\text{where }s_{i-1}<l+h\le s_i .
\end{equation}
We can omit spacings less than $\frac12\min_i\mu_i$. The assignment
is then finite. Only the resulting $N$ weights per choice enter the
rest of the construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[teal!13] (1,1.05) rectangle (5,1.47);
\fill[navy!6] (5,1.05) rectangle (9,1.47);
\draw[navy] (1,1.05) rectangle (9,1.47);
\draw[navy] (5,1.05)--(5,1.47);
\node[above] at (1,1.47) {$l$};
\node[above] at (5,1.47) {$l+h/2$};
\node[above] at (9,1.47) {$l+h$};
\draw[navy] (0,0)--(12,0);
\draw[teal,very thick] (7.8,0)--(9.92,0);
\foreach \x/\lab in {.3/{s_{j-1}},3.35/{s_j},5.72/{s_{j+1}},7.8/{s_{i-1}},9.92/{s_i},11.63/{s_v}}{
 \draw[navy] (\x,.09)--(\x,-.09) node[below] {$\lab$};}
\draw[guide] (3.35,.1)--(3.35,1.28);
\fill[teal] (3.35,1.28) circle (1.7pt);
\draw[rust,thick,-{Stealth}] (9,1.07)--(9,.06);
\node[rust,right] at (9,.63) {add to $w_i$};
\end{tikzpicture}
\caption{A dyadic interval in the slope coordinate. The boundary $s_j$
falls in its left half, and its right endpoint belongs to $(s_{i-1},s_i]$.
The horizontal gap $X_{j+1}-X_j$ contributes to $w_i$ by \eqref{eq:assign}.}
\label{fig:mass}
\end{figure}

\begin{lemma}\label{lem:moments}
For every choice of weights and every $1\le u\le v\le N$,
\begin{equation}\label{eq:lower}
 \sum_{i=u+1}^{v} w_i\ge \tfrac14\sum_{i=u+1}^{v}(X_i-X_u)\mu_i.
\end{equation}
For each mixed query there is a single choice for which, simultaneously
for all nonknots $a'<T\le b$,
\begin{equation}\label{eq:upper}
 \sum_{a'<X_i<T}w_i\le8 A_T .
\end{equation}
\end{lemma}

\begin{proof}
For $u\le j<v$ choose the dyadic spacing $h$ with
$(s_v-s_j)/2<h\le s_v-s_j$. This spacing is above the truncation threshold.
At least two of the five translations put $s_j$ in the left half of
a grid interval of length $h$, so at least one survives. The right endpoint
of that interval lies in $(s_j,s_v]$, as in Figure~\ref{fig:mass}.
It assigns at least $(X_{j+1}-X_j)(s_v-s_j)/4$ to a weight counted
on the left of \eqref{eq:lower}. Sum over $j$ and use \eqref{eq:parts}.

For the upper bound omit a translation so that no retained endpoint in
$(s(a'),s(b)]$ has spacing greater than $5V(a',b)$. This is possible by
the grid property. By \eqref{eq:mixed}, $V(o,a')>5V(a',b)$. Thus every
contributing interval ending in $(s(a'),s(b)]$ begins strictly after $s(o)$.

Fix $T$ and let $v$ count the knots before $T$. For a given gap $j$ to
contribute to the left side of \eqref{eq:upper}, we must have
$s_j>s(o)$ and $h\le2(s_v-s_j)$. In each translation at most one interval
of a given length contributes for this gap. Summing $h/2$ over the possible
lengths gives at most $2(s_v-s_j)$. Sum over the four translations and
apply \eqref{eq:parts}, starting at the first knot strictly after $o$.
Its abscissa exceeds $o$, so the resulting moment is at most $A_T$.
This proves \eqref{eq:upper}.
\end{proof}

In particular, if $x<y$ and at least one knot is at or to the left of $x$,
then
\begin{equation}\label{eq:local}
 \sum_{x<X_i<y}w_i\ge\tfrac14 U_x(x,y).
\end{equation}
Indeed, in \eqref{eq:lower} take $u=\#\{i:X_i\le x\}$ and
$v=\#\{i:X_i<y\}$. The gap starting at $X_u$ is included, even when
$X_u<x$.

\subsection{Replacing sums by maxima}\label{sec:priorities}

We next encode a list of nonnegative weights by a list of priorities.
Given weights of total mass $S>0$, partition $(0,S]$ into successive
intervals of the specified lengths, open on the left and closed on the
right. Use the three translations from the beginning of this section,
scaling the grids by $S$. For a fixed translation the priority of an index
is the largest spacing at which a grid point falls in its mass interval.
Give an empty interval priority zero.

On any nonempty consecutive index set of total mass $D$, the largest
priority is at least $D/2$ for each translation. For $D>0$ this follows
by taking the largest spacing at most $D$. At least two translations
give maximum at most $3D$ by the grid property. In particular, given
two consecutive index sets, a single translation works for the two upper
bounds simultaneously.

Apply this construction to the weights $w_i$ to obtain numbers $D_i$,
and independently to the masses $\mu_i$ to obtain numbers $Q_i$. Here
$w_1=D_1=0$ and $w_i>0$ for $i>1$ by \eqref{eq:lower}.
There are $5\cdot3\cdot3=45$ choices in total.

We use two strict orders on the indices. Write $\QQ_i=(Q_i,-i)$ with
lexicographic comparison. Replace the first list by
\begin{equation}\label{eq:promote}
 P_j=\max\{D_i:i\le j,\ \QQ_j=\max_{i\le k\le j}\QQ_k\},
 \qquad \PP_j=(P_j,j).
\end{equation}
Thus $D_i$ contributes to $P_j$ precisely when $j$ is a record of the
second order starting at $i$. We refer to $P_i,Q_i$ as the numerical
priorities and to $\PP_i,\QQ_i$ as the ranks. For every $i\le j$ we have
\begin{equation}\tag{J}\label{eq:joint}
 k=\underset{i\le h\le j}{\arg\max}\ \QQ_h
 \quad\Longrightarrow\quad \PP_k\ge\PP_i,\quad \QQ_k\ge\QQ_j .
\end{equation}
Indeed, every index eligible in the maximum defining $P_i$ is eligible
for $P_k$, and ties in $P$ favor the later index. The importance of
\eqref{eq:joint} is that a large first priority followed by a large second
priority gives a single index between them with both priorities large.

For every choice of grids and every nonempty consecutive index set $J$,
\begin{equation}\label{eq:universal}
 \max_{i\in J}P_i\ge\tfrac12\sum_{i\in J}w_i,\qquad
 \max_{i\in J}Q_i\ge\tfrac12\sum_{i\in J}\mu_i,
\end{equation}
since $P_i\ge D_i$. The following lemma explains why the increase from
$D_i$ to $P_i$ preserves the upper bounds needed for a mixed query.

\begin{lemma}\label{lem:good}
For each $T\in\{t_5,\ldots,t_{497}\}$, at least one of the 45 choices
satisfies
\begin{equation}\label{eq:good}
 \max_{a<X_i<T}P_i\le24 A_T,\qquad
 \max_{T<X_i<b}Q_i\le3 B_T .
\end{equation}
\end{lemma}

\begin{proof}
Use a system of weights satisfying \eqref{eq:upper}. Choose a translation
for the $D$ grid giving the upper bound on the knots of $(a',T)$ and one
for the $Q$ grid giving the upper bounds on both $(a,T)$ and $(T,b)$.
The second inequality of \eqref{eq:good} follows at once. For the first,
\[
 \max_{a'<X_i<a} Q_i\ge V(a',a)/2
 >3 V(a,T)\ge\max_{a<X_i<T}Q_i
\]
by \eqref{eq:universal} and \eqref{eq:mixed}. Hence for $a<X_j<T$, no
index before $a'$ can contribute to \eqref{eq:promote}. It follows that
\[
 P_j\le\max_{a'<X_i<T}D_i\le3\sum_{a'<X_i<T}w_i\le24A_T.
 \qedhere
\]
\end{proof}

\section{Selecting covers of a partial order}\label{sec:covers}

This section is purely combinatorial. We use two lists of distinct ranks
$P_i,Q_i$ on $[N]=\{1,\ldots,N\}$ satisfying \eqref{eq:joint}, dropping
the hats throughout this section. All maxima here are unique.
Define $i\prec j$ if $i<j$ and
\begin{equation}\label{eq:order}
 P_j=\max_{i\le k\le j}P_k,\qquad Q_i=\max_{i\le k\le j}Q_k .
\end{equation}
The relation is transitive, as is seen by concatenating two intervals
with a common endpoint. Write $\preceq$ for its reflexive closure.
A \emph{cover} $p\to q$ is a pair $p\prec q$ with no $k$ satisfying
$p\prec k\prec q$. We call $p$ a parent of $q$ and $q$ a child of $p$.

\begin{lemma}[Selection of covers]\label{lem:selection}
One can select at most $2N$ covers so that for every two covers
\[
 p\to r,\qquad w\to z,\qquad r\preceq w ,
\]
at least one of the two is selected.
\end{lemma}

The set of all covers can have quadratic size. Take two consecutive blocks of
equal length. In the first block both lists decrease, and in the second
both increase. Give the second block all the larger $P$-ranks and the first
block all the larger $Q$-ranks. This satisfies \eqref{eq:joint}, and every
index of the first block is a parent of every index of the second block.
Thus the option of choosing one of two covers matters.

\begin{proof}
We begin with three consequences of the definition.

\step{Blocking a cover}
For $p\prec s$, we have $p\to s$ if and only if there is no $k$ with
\begin{equation}\label{eq:block}
 p<k<s,\qquad P_k>P_p,\qquad Q_k>Q_s.
\end{equation}
One direction follows from \eqref{eq:order}. Conversely, among the
indices satisfying \eqref{eq:block} choose $k$ with largest $P_k$.
If $p\le i<k$ and $P_i>P_k$, the maximum of $Q$ on $[i,k]$ gives a
witness with larger first rank by \eqref{eq:joint}. If $k<j\le s$ and
$Q_j>Q_k$, the maximum of $Q$ on $[k,j]$ is attained strictly after $k$
and again gives a witness with larger first rank. Neither is possible.
Together with $p\prec s$, this proves $p\prec k\prec s$.

\step{Two children or two parents}
Let $M_i$ and $R_i$ be the first indices after $i$ with larger $P$ and
larger $Q$, respectively. Use $N+1$ when there is no such index.
For two children $r<r'$ of $p$ we have
\begin{equation}\label{eq:children}
 R_r\le r',
\end{equation}
since otherwise $r$ blocks $p\to r'$ by \eqref{eq:block}. For two
parents $l<y$ of $s$ we have
\begin{equation}\label{eq:parents}
 y<M_l\le s .
\end{equation}
Indeed $P_s>P_l$. If $M_l\le y$, the maximum of $Q$ on $[M_l,y]$
blocks $l\to s$ by \eqref{eq:joint}, since $P_{M_l}>P_l$ and $Q_y>Q_s$.

\step{Deletion procedure}
Form a record $(p\to r,w\to z)$ for every pair in the statement.
In a family of remaining records, call $p$ a source and $z$ a target.
If some source occurs with only one distinct first edge, select that
edge and delete every record having that source. Likewise, if some
target occurs with only one distinct last edge, select that edge and
delete all records having that target. An index can be charged at
most once as a source and once as a target. It suffices to show that
the procedure cannot stop with a nonempty family.

Suppose to the contrary that each remaining source has at least two
first edges and each remaining target has at least two last edges.
In the rest of the proof, children of a source refer to these first edges,
and parents of a target to these last edges. Note that for any record
the source $p$ satisfies $p\prec w$ by transitivity.

\step{Choosing a starting index}
For an index $l$ write $\mathcal P(l)$ if no remaining target $s\in(l,R_l)$
has parents $q,y$ with $q<l\le y$.
Choose the largest $l$ satisfying $\mathcal P(l)$ for which
$(l,\min(M_l,R_l))$ contains a source. This is possible by adjoining
the sentinel $l=0$ with $P_0=Q_0=+\infty$ and $M_0=R_0=N+1$.
Let $p$ be the first source
after $l$, so $p<\min(M_l,R_l)$.

\step{Passing to a child}
For each child $r$ of $p$ we have $R_r\le R_p\le R_l$. Here we use
that $j\in(i,R_i)$ implies $R_j\le R_i$, and that $p\to r$ implies
$r<R_p$. Suppose $\mathcal P(r)$ fails. There is a target $s\in(r,R_r)$
with parents $q<r\le y$. We distinguish three possibilities for $q$.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item If $q<l$, these same parents contradict $\mathcal P(l)$.
\item If $l<q<p$, then $P_q<P_l$ since $p<M_l$. The source paired with
$q\to s$ must lie strictly between $l$ and $q$. Indeed, it precedes $q$
in the partial order, so the interval from this source to $q$ has maximum
first rank at $q$ and cannot include $l$. This contradicts the choice of $p$.
\item If $p\le q<r$, then $P_q<P_r$ and $Q_r>Q_s$, so $r$ blocks $q\to s$.
\end{itemize}
It follows that $q=l$ (impossible for the sentinel). By \eqref{eq:parents},
\[
 r\le y<M_l\le s<R_r .
\]
The intervals $[r,R_r)$ for different children of $p$ are disjoint by
\eqref{eq:children}. At most one of them contains $M_l$, so some child
$r$ satisfies $\mathcal P(r)$.

\step{Contradiction}
Choose a remaining record $(p\to r,w\to z)$ with this child.
We claim that $\mathcal P(w)$ holds. This is immediate when $r=w$.
Otherwise $r\prec w$, so $R_w\le R_r$. If $s\in(w,R_w)$ had parents
$q<w\le y$, then $q<r$ would contradict $\mathcal P(r)$. For $r\le q<w$
we would have $P_q<P_w$ and $Q_w>Q_s$, so $w$ would block $q\to s$.

Now $z<R_w$ and $z$ has a parent $y$ other than $w$. By $\mathcal P(w)$
we must have $y>w$. Equation~\eqref{eq:parents} gives
$w<y<\min(M_w,R_w)$. In particular $P_y<P_w$. The source paired with
$y\to z$ therefore lies strictly between $w$ and $y$, as in the second
case above. Thus $w>l$ satisfies both requirements in the choice of $l$,
a contradiction.
\end{proof}

\subsection{Maximal indices in an interval}

For a consecutive index set $I$ call $i\in I$ \emph{maximal in $I$} if no
$j\in I$ has both $P_j>P_i$ and $Q_j>Q_i$. Maximality here refers to
coordinatewise dominance of the ranks, a different order from $\prec$.

\begin{lemma}\label{lem:front}
In increasing index order, the maximal indices in $I$ form a chain under
$\prec$. Two consecutive members $p,q$ of this chain form a cover in the
full order. Moreover there exists $p\le z<q$ such that
\begin{equation}\label{eq:front}
 P_i\le P_p\quad(i\in I,\ i\le z),\qquad
 Q_i\le Q_q\quad(i\in I,\ i>z).
\end{equation}
\end{lemma}

\begin{proof}
Let $p<q$ be maximal in $I$. For any $i\in[p,q]$ with $P_i>P_q$,
property \eqref{eq:joint} on $[i,q]$ gives an index dominating $q$.
Indeed the index has larger first rank, so it is distinct from $q$ and
its second rank is strictly larger as well. Likewise, $Q_i>Q_p$ would
contradict maximality of $p$ by \eqref{eq:joint} on $[p,i]$. Thus $p\prec q$.

Now let $p,q$ be consecutive maximal indices. There is no index in $I$
with both $P_i>P_p$ and $Q_i>Q_q$. Otherwise a maximal index with both
properties would lie strictly between $p$ and $q$, since the first ranks
increase and the second ranks decrease along the chain. In particular
there is no blocker in $(p,q)\subset I$, proving the cover assertion.

Take $z$ to be the last index in $I$ with $Q_z>Q_q$. Then $z\ge p$.
If $z>q$, \eqref{eq:joint} on $[q,z]$ contradicts maximality of $q$.
Finally, $P_i>P_p$ for $i\in I$, $i\le z$, would give an index with
both forbidden inequalities by \eqref{eq:joint} on $[i,z]$. This proves
\eqref{eq:front}.
\end{proof}

\section{Completing the construction}\label{sec:finish}

We return to the 45 choices of \secref{sec:weights}, using the ranks
$\PP,\QQ$ in the order lemmas and the numerical values $P,Q$ for
estimates of distances and heights.

\subsection{The points placed in advance}

For each choice apply \lemref{lem:selection} to the full set of knots.
For every selected cover $p\to q$ put
\begin{equation}\label{eq:locate}
 d=P_p,\qquad e=Q_q,\qquad
 h=\max\{i<p:Q_i\ge e\},\qquad m=X_h+d/e.
\end{equation}
Insert the points of \eqref{eq:mesh} at this $m$, skipping the cover
if $d$ or $e$ is zero, $h$ is undefined, or $m$ lies outside the domain
of $g$. This is the whole construction for mixed sequences. In particular
the comparison in the definition of $h$ uses the \emph{numerical}
priorities. We will use the knot $X_h$ as an approximation to the unknown
origin $a$.

\subsection{Finding a selected cover for the query}

Call a mark $T$ good for a choice if \eqref{eq:good} holds. Consider
the 165 marks
\[
 t_5,t_8,t_{11},\ldots,t_{497}.
\]
Each is good for at least one choice by \lemref{lem:good}. Since
$165>3\cdot45$, there are four marks $T_1<T_2<T_3<T_4$ good for a
common choice. Fix that choice. We consider the maximal indices in
$I=\{i:a<X_i<b\}$.

\begin{lemma}\label{lem:between}
For successive marks $T,T'$ among these four, there is a maximal index
$i$ in $I$ such that
\[
 T<X_i<T',\qquad P_i>24A_T,\qquad Q_i>3B_{T'} .
\]
\end{lemma}

\begin{proof}
Write $T=t_j$. Since $T'\ge t_{j+3}$, we can use two intervals to find
witnesses in the required order. By \eqref{eq:local} and \eqref{eq:universal}
there is an index $u$ with $T<X_u<t_{j+2}$ such that
\[
 P_u\ge\tfrac18 U_T(T,t_{j+2})
 \ge\tfrac1{16}U_o(t_{j+1},t_{j+2})>24A_T.
\]
In the second inequality we used $X-T\ge(X-o)/2$ for $X>t_{j+1}$.
The last inequality follows by applying \eqref{eq:mixed} to
$o,t_{j+1},t_{j+2}$. This is the reason for leaving room for a whole
interval beyond $t_{j+1}$.

Likewise there is a later index $v$ with $t_{j+2}<X_v<T'$ and
$Q_v\ge V(t_{j+2},T')/2>3B_{T'}$. By \eqref{eq:joint} on $[u,v]$
there is an index satisfying both strict numerical inequalities.
A maximal index at least as high in both ranks also satisfies them.
By \eqref{eq:good} for $T$ and $T'$, that maximal index must be strictly
between the two marks.
\end{proof}

Take the cover between consecutive maximal indices straddling $T_2$, and
similarly the one straddling $T_3$. By \lemref{lem:between} both exist
and are distinct. By \lemref{lem:front} they are covers in the full order,
and the right endpoint of the first precedes or equals the left endpoint
of the second in that order. Thus \lemref{lem:selection} selects at least
one of the two. Write it as $p\to q$ and denote its mark by
$T\in\{T_2,T_3\}$.

The numerical priorities along the maximal indices are nondecreasing in
the first coordinate and nonincreasing in the second. Therefore the
witnesses in $(T_1,T_2)$ and $(T_3,T_4)$ from \lemref{lem:between},
together with \eqref{eq:good} at $T$, give
\begin{equation}\label{eq:bounds}
 24A_{T_1}<d\le24A_T,\qquad 3B_{T_4}<e\le3B_T,\qquad
 T_1<X_p<T<X_q<T_4 .
\end{equation}
In particular $d,e$ are positive.

\subsection{The split and the reference knot}

The split $z$ supplied by \lemref{lem:front} satisfies $p\le z<q$.
By \eqref{eq:universal} and \eqref{eq:front},
\[
 \sum_{\substack{i\in I\\ i\le z}} w_i\le2d,\qquad
 \sum_{\substack{i\in I\\ i>z}}\mu_i\le2e.
\]
Use \eqref{eq:lower} with $u=\#\{i:X_i\le a\}$ and $v=z$. Since
$X_u\le a$, this gives exactly the first inequality in \eqref{eq:split}.
The second is already established.

It remains to show that the location $m$ in \eqref{eq:locate} works.
By \eqref{eq:universal}, some knot in $(a,T_1)$ has second priority
at least $V(a,T_1)/2$. This exceeds $e$ by \eqref{eq:mixed} and
\eqref{eq:bounds}. As $X_p>T_1$, the index $h$ is defined and
$a<X_h<X_p$. Also $Q_p\ge Q_q=e$ because $p\prec q$.

Both $(s_{h-1},s_h]$ and $(s_{p-1},s_p]$ contain a point of the
\emph{same} grid at spacing $e$. Indeed, $Q_h,Q_p$ are at least $e$ and
all the spacings of the chosen translation are nested. The two points are
distinct by disjointness of the mass intervals. It follows that
$s_p-s_{h-1}\ge e$. Since $p\le z$, \eqref{eq:split} gives
\[
 (X_h-a)e\le \sum_{i=h}^{p}(X_i-a)\mu_i\le8d .
\]
Thus the location determined by the cover satisfies
\[
 d/e\le m-a\le9d/e .
\]
Finally, $d/e\le8 A_{T_4}/B_{T_4}$ by \eqref{eq:bounds}, and
\[
 K A_{T_4}\le U_o(T_4,b)\le(b-o)B_{T_4}.
\]
We obtain $m-a\le72(b-o)/K<b-a$, the last inequality following from
$a-o\le(b-o)/K$. This verifies all the hypotheses of
\lemref{lem:certificate} and proves that the mixed query is pierced.

\begin{proof}[Conclusion of the proof of \thmref{thm:chain}]
For each orientation take the $O(N)$ points in \lemref{lem:easy} and
the points of \eqref{eq:mesh} for the selected covers. The latter
contribute at most $45\cdot2N\cdot1249$ points. By \lemref{lem:thin},
any query missed by the former sets contains a mixed sequence in one
of the orientations. The preceding argument pierces the hull of this
sequence. Since $N=n-1$, the asserted bound follows.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

\step{Constants and construction time}
The argument bounds cardinality. The price of extracting a separated
sequence by bisection is an exponential dependence of $M$ on the
sequence length. Our numerical choices give $M=2^{4(4000\cdot502+1)}$.
It would be interesting to obtain a useful bound on the constant in
\thmref{thm:main}. A second question is whether a linear-size net can be
constructed in near-linear time. In particular, the proof of
\lemref{lem:selection} permits the enumeration of all pairs of comparable
covers before any are discarded.

\step{The role of dimension}
The linear bound for sets in convex position cannot extend to dimension
three. To make this explicit, consider the construction of Bhore, Browne,
and Zheng~\cite[Section~2.2]{BBZ}. For an even integer $q\ge2$ they lift
the translated grid
\[
 (x,y+\tau),\qquad 1\le x\le q,\quad 1\le y\le2q^2,\quad
 x,y\in\Z,\quad \tau=\frac1{9q^5},
\]
by $(u,v)\mapsto(u^2,uv,v^2)$. Their lower bound at $r=4q^2$ is
$\Omega(q^3)$. Observe that all the lifted points are exposed vertices.
Indeed, the ratios $(y+\tau)/x$ are distinct, since equality of two
ratios would make $\tau(x-x')$ an integer of absolute value less than
one, forcing $x=x'$ and then $y=y'$. For any one of the ratios $t$,
the linear functional
\[
 (X,Y,Z)\longmapsto t^2X-2tY+Z
\]
takes the value $(tu-v)^2$ on the lift of $(u,v)$ and vanishes there
only for the chosen point. Thus this construction already gives an
$\Omega(r^{3/2})$ lower bound for point sets in convex position in $\R^3$.

\section*{Statement on the use of artificial intelligence}
I (GN) provided only very general prompts. I posed the problem, suggested
directions and special cases to explore, and requested checks of the
argument. OpenAI's ChatGPT developed the mathematical proof and drafted
the manuscript, including the literature review. It also wrote and ran
code to check the combinatorial argument on small instances. The proof
does not depend on these computations.

\end{document}